\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\Fix}{Fix}
\DeclarePairedDelimiter\norm{\lVert}{\rVert}
\newcommand{\R}{\mathbb R}
\hypersetup{pdftitle={Fixed point sets of real analytic nonexpansive maps in finite dimensions},
    pdfsubject={Contributor: Sławomir Borzdyński}}

\begin{document}
\title[Fixed point sets of analytic nonexpansive maps]
{Fixed point sets of real analytic nonexpansive maps in finite dimensions}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 26, 2026}
\thanks{\textbf{AI disclosure.} This paper, including all proofs, was generated entirely by AI under the contributor's supervision.
OpenAI Codex was used for research, writing and proof review.}

\begin{abstract}
    We prove that the nonempty fixed point set of a real analytic nonexpansive map on any finite-dimensional real normed space is isometric to a linear subspace.
    The retraction obtained by Krasnoselskii iteration maps each affine tangent space at a regular point isometrically onto the entire fixed point set.
    This extends a theorem of Lins to arbitrary norms.
    There is a nonexpansive retraction whose restriction to every affine line is of class $C^1$.
    A differentiable local retraction at a given point exists exactly when the tangent cone there is a linear subspace.
    In dimension two one can take a $C^1$ retraction, with no universal positive H\"older exponent for its derivative.
    In $\ell_\infty^3$ we give a rational example for which no local retraction is differentiable at the origin.
\end{abstract}
\maketitle

\section{Introduction}

Let $X$ be a finite-dimensional real normed space and let $f:X\to X$ be real analytic and nonexpansive, that is,
$$
    \norm{f(x)-f(y)}\leq \norm{x-y}\qquad(x,y\in X).
$$
Suppose that $K=\Fix f$ is nonempty.
We consider the retraction
\begin{equation}\label{eq:iteration}
    R(x)=\lim_{n\to\infty}T^n(x),\qquad T=\tfrac12(I+f).
\end{equation}
For a polyhedral norm, Lins proved that $R$ maps some affine subspace isometrically onto $K$ \cite[Theorem~2.1]{Li2024}.
The last question in \cite[\S4]{Li2024} asks whether this holds for every norm.
All references to the statements and questions in that paper concern arXiv:2407.16671v2.

Call $a\in K$ \emph{regular} if $K$ is locally an embedded real analytic submanifold near $a$.
Write $T_aK$ for its linear tangent space.
We obtain the following answer.

\begin{theorem}\label{thm:metric}
    For every regular point $a$ of $K$, the restriction
    $$
        R:a+T_aK\to K
    $$
    is a surjective isometry.
    Moreover, for $E=T_aK$ there is a linear projection $Q:X\to E$ of norm at most one such that, with $\gamma(u)=R(a+u)$ for $u\in E$,
    \begin{equation}\label{eq:projection}
        Q(\gamma(u)-a)=u,\qquad
        R(x)=\gamma(Q(x-a))\quad(x\in\operatorname{aff}K).
    \end{equation}
\end{theorem}

The regular points are dense in the analytic set $K$.
Thus the theorem supplies a global parametrization even when $K$ has singular points.
There are two steps in the proof.
Analytic continuation along a chord gives exact control of the distance from one endpoint under $R$.
We use this identity to dilate $K$ about a regular point.
The fundamental class of a real analytic set modulo two ensures that the dilations cover all regular patches of maximal dimension.
We then recover distances between arbitrary points by examining the supporting functionals of a countable family of chords.

Questions~4.1 and~4.2 of \cite{Li2024} ask, for polyhedral norms, whether $K$ is a differentiable manifold and whether it admits a differentiable nonexpansive retraction.
We take the first question to concern the embedding in $X$.
An abstract smooth structure can always be transported from $E$ by the isometry.
A local retraction at $x\in K$ is a map $r:U\to K$ defined on an open neighbourhood of $x$ and fixing $U\cap K$ pointwise.
Differentiability means Fr\'echet differentiability.

\begin{theorem}\label{thm:regularity}
    The map $P(x)=\gamma(Q(x-a))$ on $X$ is a nonexpansive retraction onto $K$ of class $C^1$ on every affine line.
    If $\dim E\leq 1$ or $\dim X\leq 2$, then $P$ is of class $C^1$ on $X$ and $K$ is an embedded $C^1$ submanifold.
\end{theorem}

At every $x\in K$, including singular points, $R$ maps the tangent cone translated to $x$ isometrically onto $K$.
Linearity of the cone characterizes differentiability of $P$ at $x$ and the existence of \emph{any} local retraction differentiable at $x$ (Proposition~\ref{prop:point}).

Both questions about differentiability have negative answers in dimension three.
In Section~\ref{sec:example} a single rational map on $\ell_\infty^3$ gives a fixed graph with three independent tangent directions at the origin and no local retraction differentiable there.
Section~\ref{sec:plane} shows that even on $\ell_\infty^2$ no fixed exponent $\alpha>0$ guarantees a local $C^{1,\alpha}$ retraction.
Here $\ell_\infty^m$ denotes $\R^m$ with the maximum norm.

\section{Chords and surjectivity}

We start with a short proof of convergence in \eqref{eq:iteration}.
The orbit $x_n=T^nx$ is bounded because its distance to any fixed point is nonincreasing.
The sequence $\norm{x_{n+1}-x_n}$ decreases to some $\delta\geq0$.
If $u$ is a cluster point of the orbit, then all increments $b_i=T^{i+1}u-T^iu$ have norm $\delta$ by continuity.
Since
$$
    2b_{i+1}=b_i+f(T^{i+1}u)-f(T^iu),
$$
a functional of norm one attaining $\delta$ on $b_{i+1}$ also attains $\delta$ on $b_i$.
If $\delta>0$, a norming functional for $b_{N-1}$ therefore gives $\norm{T^Nu-u}=N\delta$ for every $N\geq1$, contradicting boundedness.
Thus $Tu=u$, and the nonincreasing sequence $\norm{x_n-u}$ tends to zero.
This proves convergence, and the limit $R$ is a nonexpansive retraction onto $K$.

For $d\ne0$, put
$$
    J(d)=\{\varphi\in X^*:\norm{\varphi}=1,\ \varphi(d)=\norm{d}\}.
$$
The following identity uses analyticity of the finite iterates only.

\begin{lemma}\label{lem:chord}
    Let $p,q\in K$, $d=q-p\ne0$, and $\varphi\in J(d)$.
    Then for every $t\in\R$,
    \begin{equation}\label{eq:chord}
        \varphi(R(p+td)-p)=t\norm{d},\qquad
        \norm{R(p+td)-p}=|t|\norm{d}.
    \end{equation}
\end{lemma}

\begin{proof}
    For $0\leq t\leq1$, nonexpansiveness of $T^n$ at the two endpoints gives
    $$
        \norm{d}-(1-t)\norm{d}
        \leq\varphi(T^n(p+td)-p)\leq t\norm{d}.
    $$
    The middle expression is real analytic in $t$ on the whole line.
    It therefore equals $t\norm{d}$ everywhere.
    Passing to the limit proves the first identity.
    Nonexpansiveness at $p$ gives the matching upper bound for the norm.
\end{proof}

We recall the topological fact that will allow us to reverse the dilation in \eqref{eq:chord}.
The use of proper maps is important since $K$ need not be compact.

\begin{lemma}\label{lem:proper}
    Let $Y$ be a nonempty closed real analytic subset of a Euclidean space, of dimension $m$.
    If $D:Y\to Y$ is properly homotopic to the identity, its image contains every regular point of local dimension $m$.
\end{lemma}

\begin{proof}
    We use Borel--Moore homology with coefficients in $\mathbb F_2$.
    The regular $m$-dimensional locus is open and its complement has dimension at most $m-1$.
    This follows locally from the decomposition into irreducible analytic germs and the dimension estimate for their exceptional sets \cite[\S3.5]{BoHa1961}.
    One discards the lower-dimensional components and the pairwise intersections of distinct top-dimensional components as well.
    In particular, lower-dimensional open pieces are allowed in the definition of a space of type $\mathrm{VS}_m$ in \cite[\S2.1]{BoHa1961}.

    By the fundamental class theorem of Borel and Haefliger \cite[\S2.2 and Theorem~3.7]{BoHa1961}, there is a class
    $$
        [Y]\in H_m^{\mathrm{BM}}(Y;\mathbb F_2)
    $$
    whose local image at each regular $m$-dimensional point is nonzero.
    Proper homotopy invariance gives $D_*[Y]=[Y]$.
    Equivalently, one can dualize the action on compactly supported cohomology over the field $\mathbb F_2$ \cite[\S1.3]{BoHa1961}.
    Since $D$ is proper, its image is closed.
    If a regular $m$-dimensional point were missed, $D$ would factor properly through a closed subset disjoint from a neighbourhood of that point.
    The restriction of $D_*[Y]$ to this neighbourhood would vanish, a contradiction.
\end{proof}

\begin{proposition}\label{prop:onto}
    All regular points of $K$ have the same local dimension $m=\dim K$.
    For every such point $p$,
    $$
        R(p+T_pK)=K.
    $$
\end{proposition}

\begin{proof}
    The set $K$ is the closed real analytic zero set of $f-I$.
    Fix any regular point $p$ and write $E=T_pK$.
    For $s>0$ define
    $$
        D_s(y)=R(p+s(y-p))\qquad(y\in K).
    $$
    By Lemma~\ref{lem:chord},
    \begin{equation}\label{eq:dilation}
        \norm{D_s(y)-p}=s\norm{y-p}.
    \end{equation}
    Varying $s$ over the closed interval with endpoints $1$ and $n$, for an integer $n\geq 1$, gives a proper homotopy from the identity to $D_n$.
    Indeed, the inverse image of a compact set under the homotopy is closed and bounded by \eqref{eq:dilation}.

    If $q$ is any regular point of dimension $m$, Lemma~\ref{lem:proper} gives $y_n\in K$ with $D_n(y_n)=q$.
    Then
    $$
        n\norm{y_n-p}=\norm{q-p}.
    $$
    Thus $y_n\to p$ and a subsequence of $n(y_n-p)$ converges to some $v\in E$, by regularity at $p$.
    Continuity gives $R(p+v)=q$.

    The Lipschitz image of $p+E$ therefore contains an $m$-dimensional manifold patch.
    Comparing Hausdorff dimensions gives $\dim E\geq m$, hence equality.
    As $p$ was arbitrary, every regular point has dimension $m$.
    Regular points are dense, by the same local description of analytic germs used in Lemma~\ref{lem:proper}, applied in each nonempty relatively open subset.

    Finally, for every $v\in E$ there is a differentiable arc $y(t)$ in $K$ with $y(0)=p$ and $y'(0)=v$.
    Taking $y=y(t)$ and $s=1/t$ in \eqref{eq:dilation} and letting $t\downarrow0$ yields
    $$
        \norm{R(p+v)-p}=\norm{v}.
    $$
    Consequently $R(p+E)$ is closed, by compactness of bounded closed balls in $E$.
    It contains all regular points and is contained in $K$, as required.
\end{proof}

\section{Supporting functionals and a linear projection}

The next observation transfers information about a norm on a chord to points away from the chord.
For $d\ne0$, the right derivative of $s\mapsto\norm{d+sh}$ at zero is $\max_{\varphi\in J(d)}\varphi(h)$ and the left derivative is the corresponding minimum.
Indeed, for $s>0$ the difference quotient lies between $\varphi(h)$ and $\varphi_s(h)$ for any $\varphi\in J(d)$ and $\varphi_s\in J(d+sh)$.
Every cluster point of $\varphi_s$ as $s\downarrow0$ belongs to $J(d)$.
Replacing $h$ by $-h$ gives the other derivative.

\begin{lemma}\label{lem:squeeze}
    Let $p,q\in K$ be distinct and $d=q-p$.
    If the functionals in $J(d)$ agree on a vector $h\in X$, then for each $\varphi\in J(d)$,
    $$
        \varphi(R(p+h)-p)=\varphi(h).
    $$
\end{lemma}

\begin{proof}
    By \eqref{eq:chord} at $t$ and $-t$ and nonexpansiveness, for $t>0$ we have
    $$
        t\norm{d}-\norm{td-h}
        \leq\varphi(R(p+h)-p)
        \leq\norm{td+h}-t\norm{d}.
    $$
    Letting $t\to\infty$ gives the left and right derivatives just computed.
    They agree by hypothesis.
\end{proof}

We first work at a single regular point chosen to give enough such functionals.
Put $V=\operatorname{span}(K-K)$, so $\operatorname{aff}K=p+V$ for any $p\in K$.

\begin{proof}[Proof of Theorem~\ref{thm:metric}]
    If $m=0$, Proposition~\ref{prop:onto} gives a singleton and the claims are immediate.
    Suppose $m>0$ and choose a countable dense set $\{q_j:j\geq1\}$ in $K$.
    On an $m$-dimensional regular coordinate patch the functions
    $$
        x\mapsto\norm{q_j-x}
    $$
    are locally Lipschitz in the coordinates.
    By Rademacher's theorem there is a point $p$ of the patch, distinct from all $q_j$, at which every one of these functions is differentiable in the coordinates.
    Write $E=T_pK\subseteq V$, $d_j=q_j-p$, and $\gamma(u)=R(p+u)$ on $E$.

    For $u\in E$ take an arc $x(s)=p+su+o(s)$ in the patch.
    Differentiability of $\norm{q_j-x(s)}$ at zero implies that of $\norm{d_j-su}$ there, since the error is $o(|s|)$.
    The derivative formula above shows that all members of $J(d_j)$ agree on $E$.
    Thus Lemma~\ref{lem:squeeze} gives
    \begin{equation}\label{eq:first}
        \varphi(\gamma(u)-p)=\varphi(u)
        \qquad(u\in E,\ \varphi\in J(d_j)).
    \end{equation}
    By Proposition~\ref{prop:onto}, $\gamma(E)=K$.
    Hence for fixed $j$ the members of $J(d_j)$ agree on $K-p$ and therefore on $V$.
    Applying Lemma~\ref{lem:squeeze} a second time gives
    \begin{equation}\label{eq:second}
        \varphi(R(p+z)-p)=\varphi(z)
        \qquad(z\in V,\ \varphi\in J(d_j)).
    \end{equation}

    Choose one $\varphi_j\in J(d_j)$ for each $j$.
    This family norms $E$, that is,
    $$
        \sup_j\varphi_j(u)=\norm{u}\qquad(u\in E).
    $$
    Indeed, each unit vector of $E$ is a limit of normalized chords from $p$ to points of $K$, by taking an arc through $p$.
    Density allows the other endpoints to be chosen among the $q_j$.
    Since $\varphi_j(d_j/\norm{d_j})=1$, the assertion follows.
    Now \eqref{eq:first} yields
    $$
        \norm{\gamma(u)-\gamma(v)}
        \geq\sup_j\varphi_j(u-v)=\norm{u-v}.
    $$
    Nonexpansiveness gives equality, so $\gamma:E\to K$ is a surjective isometry.

    Define $F:X\to E$ by $F(z)=\gamma^{-1}(R(p+z))$.
    The map $F$ is $1$-Lipschitz.
    By \eqref{eq:first} and \eqref{eq:second},
    $$
        \varphi_j(F(z))=\varphi_j(z)\qquad(z\in V,\ j\geq1).
    $$
    Since the restrictions of the $\varphi_j$ separate points of $E$, $A=F|_V$ is linear.
    Also $A|_E=I_E$.

    We give the extension argument to retain the norm bound on all of $X$.
    Mollify $F$ on $X$ with a nonnegative smooth approximate identity to obtain smooth $1$-Lipschitz maps $F_\varepsilon:X\to E$ converging locally uniformly to $F$.
    Take a nonnegative smooth compactly supported density $\rho$ on $V$ of integral one with respect to Lebesgue measure $dz$.
    The linear operators
    $$
        Q_\varepsilon=\int_V DF_\varepsilon(z)\rho(z)\,dz:X\to E
    $$
    have norm at most one.
    For $h\in V$, integration by parts on $V$ gives
    $$
        Q_\varepsilon h=-\int_V F_\varepsilon(z)\,\partial_h\rho(z)\,dz
        \ \to\ -\int_V Az\,\partial_h\rho(z)\,dz=Ah.
    $$
    A subsequential limit $Q$ as $\varepsilon\downarrow0$ is a linear extension of $A$ of norm at most one.
    It fixes $E$, and \eqref{eq:projection} follows at $p$ from the definition of $F$.

    Finally let $a$ be any regular point.
    Since $Q$ preserves norms on $K-K$ by \eqref{eq:projection} and the isometry of $\gamma$, it preserves norms on $T_aK$ by taking limits along arcs.
    Proposition~\ref{prop:onto} gives $\dim T_aK=\dim E$, so $B=Q|_{T_aK}:T_aK\to E$ is a surjective linear isometry.
    For $u\in T_aK$ we have
    $$
        R(a+u)=\gamma(Q(a-p)+Bu).
    $$
    This is a surjective isometry in $u$.
    The projection $Q_a=B^{-1}Q$ has norm at most one and satisfies \eqref{eq:projection} at $a$ with the new parametrization $u\mapsto R(a+u)$.
\end{proof}

\section{Differentiability along lines}

Fix a regular point $a$ and take $E$, $\gamma$ and $Q$ as in Theorem~\ref{thm:metric}.
The key consequence of the linear coordinates is that, for $u,v\in E$, the graph of $t\mapsto\gamma(u+tv)$ is exactly the real analytic set
\begin{equation}\label{eq:graph}
    \{(t,x)\in\R\times X:f(x)=x,\ Q(x-a)=u+tv\}.
\end{equation}
Uniqueness for both signs of $t$ will rule out a corner in the curve.

\begin{lemma}\label{lem:curve}
    Let $z$ be a locally Lipschitz map from an open interval into a finite-dimensional real vector space.
    If its graph is a real analytic set, then $z$ is of class $C^1$ and its derivative is locally H\"older continuous with a possibly point-dependent positive exponent.
\end{lemma}

\begin{proof}
    By translation it suffices to work near $0$ with $z(0)=0$.
    Apply the real analytic curve selection lemma \cite[(7.2), p.~40]{Ru1986} to the semianalytic part of the graph with first coordinate positive.
    We obtain a real analytic arc $(t(s),x(s))$ through $(0,0)$ with $t(s)>0$ and $x(s)=z(t(s))$ for small $s>0$.
    Write $t(s)=s^k b(s)$ with $b(0)>0$ and $k\geq1$.
    The analytic change of variable $s\mapsto s b(s)^{1/k}$ yields an arc $(s^k,w(s))$.
    The local defining equations of the graph hold along this arc for positive $s$ and hence, by analyticity, for both signs.
    Thus
    $$
        w(s)=z(s^k)\qquad(|s|\ \text{small}).
    $$

    If $k$ is even, uniqueness makes $w$ even.
    Its convergent power series gives $w(s)=w_1(s^2)$ with $w_1$ analytic.
    The arc $(r^{k/2},w_1(r))$ lies on the graph for $r>0$ and again for both signs by the defining equations.
    Repeating, we can assume $k$ odd.
    The Lipschitz bound gives $w(s)=O(|s|^k)$.
    Thus for some vector $c$ we have
    $$
        w(s)=cs^k+O(|s|^{k+1}),\qquad
        w'(s)=kcs^{k-1}+O(|s|^k)
    $$
    by analyticity.
    As $s^k$ ranges over a neighbourhood of zero, the first expansion gives $z'(0)=c$.
    For $s\ne0$ the derivative $z'(s^k)=w'(s)/(ks^{k-1})$ tends to $c$.
    In fact $s\mapsto z'(s^k)$ is analytic near zero, since the quotient has a removable singularity.
    Composing with the real $k$th root shows that $z'$ is locally H\"older continuous of exponent $1/k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:regularity}]
    Formula \eqref{eq:projection} makes $P$ a nonexpansive retraction.
    By \eqref{eq:graph} and Lemma~\ref{lem:curve}, $\gamma$ is $C^1$ on every affine line in $E$.
    The same holds for $P$ on lines in $X$.
    If $\dim E\leq1$, this gives $\gamma\in C^1(E,X)$, so $P$ is $C^1$ and $K$ is the graph over $E$ of the $C^1$ function $u\mapsto\gamma(u)-a-u$ with values in $\ker Q$, translated by $a$.
    If $\dim X\leq2$, the only remaining case is $E=X$, when $Q=I$ and \eqref{eq:projection} gives $K=X$.
\end{proof}

At a singular point the tangent space in Theorem~\ref{thm:metric} has a natural replacement.
Let $C_xK$ be the tangent cone consisting of all limits of
$$
    (y_j-x)/t_j,\qquad y_j\in K,\quad t_j>0,\quad t_j\to0.
$$
This is the cone of limiting secants, with no convex hull taken.

\begin{proposition}\label{prop:point}
    For every $x=\gamma(w)\in K$, the restriction of $R$ to $x+C_xK$ is a surjective isometry onto $K$.
    The following conditions are equivalent.
    \begin{enumerate}
        \item Some local retraction onto $K$ at $x$ is differentiable at $x$.
        \item The cone $C_xK$ is a linear subspace.
        \item The map $\gamma$ is differentiable at $w$.
        \item The nonexpansive retraction $P$ is differentiable at $x$.
    \end{enumerate}
\end{proposition}

\begin{proof}
    By Lemma~\ref{lem:curve} and \eqref{eq:graph} the map
    $$
        D_w(u)=\lim_{t\to0}\frac{\gamma(w+tu)-x}{t}
        \qquad(u\in E)
    $$
    is defined everywhere.
    It is homogeneous over $\R$, and it is an isometry since each difference quotient is an isometry in $u$.
    By \eqref{eq:projection}, $QD_w(u)=u$.

    We claim $C_xK=D_w(E)$.
    One inclusion follows by taking $t\downarrow0$.
    Conversely, if $(y_j-x)/t_j\to v$, put $u_j=Q(y_j-x)/t_j$.
    Then $u_j\to Qv$ and $y_j=\gamma(w+t_j u_j)$.
    Replacing $u_j$ by $Qv$ in the difference quotient changes its value by $\norm{u_j-Qv}$ in norm, so $v=D_w(Qv)$.
    Since $C_xK\subseteq V$, \eqref{eq:projection} gives
    $$
        R(x+D_w(u))=\gamma(w+u),
    $$
    proving the isometry assertion.

    If $r$ is a local retraction differentiable at $x$ with derivative $L$, its action on the defining secants gives $Lv=v$ for $v\in C_xK$.
    Conversely, $(r(x+th)-x)/t\to Lh$ as $t\downarrow0$ for every $h\in X$.
    Thus $C_xK=\operatorname{ran} L$.
    If $C_xK$ is linear, $D_w$ is linear as the inverse of $Q|_{C_xK}$.
    The difference quotients converge uniformly on the compact unit sphere of $E$ by equicontinuity, so in this case $\gamma$ is Fr\'echet differentiable at $w$ with derivative $D_w$.
    The remaining implications follow from the formula for $P$ and the fact that $P$ is a retraction.
\end{proof}

\section{Failure of differentiability in dimension three}\label{sec:example}

The construction uses a monotone rational function with cubic degeneracy at zero.
Its derivative is bounded on the line, while the cubic terms give a nonlinear directional derivative for the fixed graph.

\begin{theorem}\label{thm:analytic-counterexample}
    Set
    $$
        \phi(s)=\frac{s^3}{1+s^2},\qquad
        H(a,b,y)=\phi(y-a)+\phi(y-b)+\phi(y),
    $$
    and define $f:\ell_\infty^3\to\ell_\infty^3$ by
    $$
        f(a,b,y)=\left(a,b,y-\frac14H(a,b,y)\right).
    $$
    Then $f$ is globally real analytic, order preserving and nonexpansive.
    There is a globally $1$-Lipschitz function $g:\ell_\infty^2\to\mathbb R$, analytic away from the origin, such that
    $$
        K:=\Fix f=\{(a,b,g(a,b)):(a,b)\in\mathbb R^2\}.
    $$
    The graph $K$ is isometric to $\ell_\infty^2$.
    No local retraction onto $K$ is differentiable at the origin.
    Nevertheless,
    $$
        P(a,b,y)=(a,b,g(a,b))
    $$
    is a nonexpansive retraction, $f^n\to P$ locally uniformly and $Pf=fP=P$.
    The same $P$ preserves every closed $f$-invariant subset of $\mathbb R^3$.
\end{theorem}

\begin{proof}
    We first verify the global hypotheses.
    The denominator $1+s^2$ never vanishes on the real line, so $\phi$, $H$ and $f$ are real analytic on their whole real domains.
    Moreover,
    $$
        \phi'(s)=\frac{s^2(s^2+3)}{(1+s^2)^2},
        \qquad
        \frac98-\phi'(s)=\frac{(s^2-3)^2}{8(1+s^2)^2}.
    $$
    Thus $0\leq\phi'(s)\leq9/8$.
    With $A=\phi'(y-a)$, $B=\phi'(y-b)$ and $C=\phi'(y)$, the Jacobian is
    $$
        Df(a,b,y)=
        \begin{pmatrix}
            1&0&0\\
            0&1&0\\
            A/4&B/4&1-(A+B+C)/4
        \end{pmatrix}.
    $$
    Its entries are nonnegative, since the last diagonal entry is at least $5/32$.
    Its row sums are $1$, $1$ and $1-C/4\leq1$.
    Hence $f$ is order preserving, and integration of the Jacobian along line segments proves nonexpansiveness in the maximum norm.

    We next identify the fixed set.
    The function $\phi$ is strictly increasing and maps $\mathbb R$ onto $\mathbb R$.
    For fixed $a,b$, the same properties hold for $y\mapsto H(a,b,y)$, so it has a unique zero $g(a,b)$.
    In particular, $g(0,0)=0$, and comparison at $\min(0,a,b)$ and $\max(0,a,b)$ gives
    $$
        \min(0,a,b)\leq g(a,b)\leq\max(0,a,b),
        \qquad |g(a,b)|\leq\max(|a|,|b|).
    $$
    This gives the stated graph description of $K$.

    To prove the Lipschitz bound, put
    $$
        \delta=\max(|a-a'|,|b-b'|),\qquad y=g(a,b).
    $$
    Monotonicity of $\phi$ gives
    $$
        H(a',b',y-\delta)\leq H(a,b,y)=0
        \leq H(a',b',y+\delta).
    $$
    Uniqueness of the zero therefore yields
    $$
        |g(a',b')-g(a,b)|\leq\delta.
    $$
    Also, $H_y=\phi'(y-a)+\phi'(y-b)+\phi'(y)$ vanishes only at $(a,b,y)=0$.
    The analytic implicit function theorem shows that $g$ is analytic away from the origin.
    Since $g$ is $1$-Lipschitz, the map $(a,b)\mapsto(a,b,g(a,b))$ is an isometry from $\ell_\infty^2$ onto $K$.

    We now examine three directions of the graph at the origin.
    For fixed $a,b$ and $t>0$, write $w_t=g(ta,tb)/t$.
    The bound above makes $w_t$ bounded, and the zero equation divided by $t^3$ is
    $$
        \frac{(w_t-a)^3}{1+t^2(w_t-a)^2}
        +\frac{(w_t-b)^3}{1+t^2(w_t-b)^2}
        +\frac{w_t^3}{1+t^2w_t^2}=0.
    $$
    Every accumulation point of $w_t$ solves
    $$
        (w-a)^3+(w-b)^3+w^3=0.
    $$
    The left side is strictly increasing in $w$ and has a unique zero, denoted by $G(a,b)$.
    Consequently, $g(ta,tb)/t\to G(a,b)$.
    Put $\beta=2^{1/3}$ and $c=1/(1+\beta)$.
    Direct substitution gives
    $$
        G(1,0)=G(0,1)=c,\qquad G(1,1)=\beta c.
    $$
    Thus the three directions
    $$
        v_1=(1,0,c),\qquad v_2=(0,1,c),\qquad
        v_3=(1,1,\beta c)
    $$
    are realized by points of $K$ approaching the origin.
    They are linearly independent, since
    $$
        \det[v_1\ v_2\ v_3]=(\beta-2)c\ne0.
    $$

    Suppose that a local retraction $r$ onto $K$ is differentiable at zero, with derivative $L$.
    As $r$ fixes zero, $r(h)=Lh+o(\norm{h}_\infty)$.
    Applying this expansion to the three graph paths used above and using that $r$ fixes each path point gives $Lv_i=v_i$ for $i=1,2,3$.
    Hence $L=I$.
    For $e_3=(0,0,1)$, it follows that
    $$
        r(te_3)=(o(t),o(t),t+o(t)).
    $$
    Every point $(u,v,w)\in K$ satisfies $|w|\leq\max(|u|,|v|)$, so this is impossible as $t\downarrow0$.
    This proves the assertion about every local retraction.

    Finally, the Lipschitz bound for $g$ shows directly that $P$ is a nonexpansive retraction.
    Fix $a,b$ and let $h(y)=y-H(a,b,y)/4$ be the last coordinate of $f$ on that fibre.
    We have $h'(y)\geq5/32$, and $h$ fixes $g=g(a,b)$.
    If $y>g$, then $g<h(y)<y$.
    If $y<g$, then $y<h(y)<g$.
    The scalar iterates are monotone and bounded, and their limit must be the unique fixed point $g$.
    This proves $f^n\to P$ pointwise.
    Equi-Lipschitz continuity and a finite-net argument give uniform convergence on every compact set.
    Taking limits in $f^{n+1}=f^n f=f f^n$ gives $Pf=fP=P$.
    If $W$ is closed and $f(W)\subseteq W$, then $f^n(W)\subseteq W$ for every $n$, whence $P(W)\subseteq W$.
\end{proof}

The same three paths settle the embedded version of Question~4.1.
By Theorem~\ref{thm:regularity}, the ambient dimension in this example is minimal for both obstructions.

\begin{corollary}
    The set $K$ in Theorem~\ref{thm:analytic-counterexample} is not an embedded differentiable submanifold of $\mathbb R^3$ in a neighbourhood of the origin.
\end{corollary}

\begin{proof}
    Each of the three independent directions $v_1,v_2,v_3$ constructed above would belong to the tangent space of such a submanifold at zero.
    That tangent space would have to be all of $\mathbb R^3$.
    An embedded submanifold of full dimension is locally open, whereas $K$ is a graph and has empty interior.
    This is a contradiction.
\end{proof}

\section{H\"older exponents in the plane}\label{sec:plane}

For a fixed curve the proof of Lemma~\ref{lem:curve} yields a local positive H\"older exponent for its derivative.
The odd order $k$ of the parametrization can, however, be arbitrarily large.
We show that this loss is unavoidable even if one is free to change the retraction.

\begin{theorem}\label{thm:holder}
    For every $0<\alpha\leq1$ there is an order preserving real analytic nonexpansive map of $\ell_\infty^2$ whose fixed point set contains zero and admits no local $C^{1,\alpha}$ retraction there.
\end{theorem}

\begin{proof}
    Choose an odd integer $m\geq3$ with $2/m<\alpha$.
    For $j=m,m+2$ put
    $$
        \phi_j(s)=\frac{s^j}{(1+s^2)^{(j-1)/2}}.
    $$
    These strictly increasing rational functions are real analytic on $\R$ and satisfy
    $$
        0\leq\phi_j'(s)=
        \left(\frac{s^2}{1+s^2}\right)^{(j-1)/2}
        \frac{j+s^2}{1+s^2}\leq j.
    $$
    Define
    $$
        H(x,y)=\phi_m(y)+\phi_{m+2}(y-x),\qquad
        f(x,y)=\left(x,y-\frac{H(x,y)}{2m+2}\right).
    $$
    The Jacobian has nonnegative entries and its second row sums to $1-\phi_m'(y)/(2m+2)$.
    As in Section~\ref{sec:example}, the map is order preserving and nonexpansive.

    For fixed $x$, the function $H(x,\cdot)$ is strictly increasing with a unique zero $g(x)$ between $0$ and $x$.
    For $t>0$ we have $0<g(t)<t$ and
    $$
        \phi_m(g(t))=\phi_{m+2}(t-g(t)).
    $$
    Since $\phi_j(s)\sim s^j$ as $s\downarrow0$, we have $g(t)^m\sim(t-g(t))^{m+2}$ as $t\downarrow0$.
    This first gives $g(t)=O(t^{1+2/m})=o(t)$ and then
    \begin{equation}\label{eq:asymp}
        g(t)\sim t^{1+2/m}.
    \end{equation}

    Suppose a local $C^{1,\alpha}$ retraction $r$ onto this graph exists at zero.
    Since $r(t,g(t))=(t,g(t))$ and $g(t)=o(t)$, its derivative at zero fixes $(1,0)$.
    The H\"older bound on the derivative gives
    $$
        r(t,0)=(t+O(t^{1+\alpha}),O(t^{1+\alpha})).
    $$
    By \eqref{eq:asymp} the second coordinate must be asymptotic to $t^{1+2/m}$, which contradicts $\alpha>2/m$.
\end{proof}


\begin{thebibliography}{9}
    \bibitem{BoHa1961}
    A. Borel and A. Haefliger,
    {\it La classe d'homologie fondamentale d'un espace analytique},
    Bull. Soc. Math. France \textbf{89} (1961), 461--513,
    \href{https://doi.org/10.24033/bsmf.1571}{doi:10.24033/bsmf.1571}.

    \bibitem{Li2024}
    B. Lins,
    {\it Real analytic nonexpansive maps on polyhedral normed spaces},
    Proc. Amer. Math. Soc. \textbf{153} (2025), no.~9, 3921--3930,
    \href{https://doi.org/10.1090/proc/17286}{doi:10.1090/proc/17286}.
    Statements and questions cited here are from the preprint
    \href{https://arxiv.org/abs/2407.16671v2}{arXiv:2407.16671v2} (20 August 2024).

    \bibitem{Ru1986}
    J. M. Ruiz,
    {\it Basic properties of real analytic and semianalytic germs},
    Publ. Inst. Rech. Math. Rennes (1986), no.~4, Alg\`ebre,
    \href{https://www.numdam.org/item/PSMIR_1986___4_29_0/}{29--51}.
\end{thebibliography}
\end{document}